\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=26mm,top=23mm,bottom=24mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype,booktabs,tabularx}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdflinkmargin=0.25pt,
  pdftitle={Sharp Transfer-Rate Equality and 1/K Storage Lower Bounds for Two-Message Tight eCK-PFS Authenticated Key Exchange},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Single-execution reductions for multi-user authenticated key exchange}}

\title{Sharp \texorpdfstring{T\kern.01em ransfer-Rate}{Transfer-Rate} Equality and 1/K Storage Lower Bounds for \texorpdfstring{T\kern.01em wo-Message}{Two-Message} Tight eCK-PFS Authenticated Key Exchange}
\author{Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}\strut}.} \and Peiwei Wu}
\date{2027-01-03}

\makeatletter
\renewcommand{\@maketitle}{%
  \begingroup\centering
  {\LARGE\bfseries\parbox{.91\linewidth}{\centering\@title}\par}\vspace{1.1em}
  {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}\vspace{.55em}
  {\@date\par}\endgroup\vspace{.9em}}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Test}{\mathsf{Test}}
\newcommand{\Reveal}{\mathsf{Reveal}}
\newcommand{\LongTerm}{\mathsf{LongTerm}}
\newcommand{\Ephemeral}{\mathsf{Ephemeral}}
\newcommand{\epref}[1]{\href{https://eprint.iacr.org/#1}{ePrint~#1}}
\newcommand{\doi}[2]{#2 \href{https://doi.org/#1}{[DOI]}}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\begin{document}
\maketitle
\begin{abstract}
In two-message multi-user eCK-PFS authenticated key exchange, the responder
can accept while the initiator waits. A reduction running the network strategy
once may learn only at the last query which key the strategy will test rather
than reveal. Under decision hardness, publicly verifiable full openings
preclude positive constant transfer; with late reconstruction, constant
classical loss requires private storage at least linear in the number of
pending exchanges.

One uniform forward reduction must cover every query-bounded strategy, even
an inefficient one, without inspecting or resetting it. Honest users register
independently, communicate publicly and share no private state. Matching
acceptances agree perfectly. We require an efficiently specified polynomial
schedule on which key length and the number of disjoint pairs grow and joint
service tends to one. For arbitrary decision laws we prove $r_*=\beta$: the optimal
fraction of distinguishing advantage transferable with zero additive error
equals the optimal oracle-free decision gap. This holds for full openings
with one exchange per pair or late reconstruction of $m$ pending keys per
pair from $o(m)$ private bits as $m$ grows.

Under decision hardness, fixed classical loss $K$ with vanishing additive
error requires $\liminf d/m\ge 1/K$ on every such late-disclosure schedule,
now allowing arbitrary private description length $d$ including encoding
overhead. We adapt the unrestricted predictor of Br\^anzei and Peres to make
no mistakes on one designated word. This eliminates the genuine-game prediction
loss while allowing simulated replies outside honest support. The bounds extend
to malicious registration preserving honest enrollment, freshness and service.
With quantum internal computation and classical dialogue we prove rate
equality in both regimes,
not the classical storage coefficient.
\end{abstract}

\begin{table}[!ht]
\centering\small
\caption{Compatibility and lower-bound comparison. A bound independent of the
session count can still depend on the number of users.}
\label{tab:scope}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}P{.24\linewidth}P{.32\linewidth}Y@{}}
\toprule
Setting & Result & Relation to one execution \\
\midrule
Multi-user primitives and NIKE \cite{BJLS16,HHK18}
 & Structural conditions force loss as the user count grows.
 & We instead use what can be certified or reconstructed at a fixed record. \\
\addlinespace[6pt]
Implicit key exchange \cite{CCGJJ19} and confirmation \cite{GGJJ23}
 & User-linear loss can be optimal; confirmation has its own cost.
 & These bounds concern particular protocols or transformations. \\
\addlinespace[6pt]
Enhanced KEM security \cite{HLG21}
 & Polynomially bounded rank yields a user-linear lower bound.
 & No KEM or rank assumption enters our description count. \\
\addlinespace[6pt]
Positive AKE proofs \cite{Han21,JKRS21,PRZ24,PWZ23}
 & Tightness in specified games and oracle models.
 & These do not assert the joint exposure and transfer guarantee here; see Table~\ref{tab:crosswalk}. \\
\midrule
Full openings here & One exchange per pair; no space bound.
 & A hard decision family precludes positive constant transfer. \\
\addlinespace[6pt]
Late disclosure here & Hard family, joint service tending to one, growing groups, concurrency and key length.
 & For fixed classical loss $K$ and vanishing error, $\liminf d/m\ge 1/K$ for private description length $d$, not entropy. \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\section{What can one execution contribute?}\label{sec:question}

A network can withhold the second packet of a two-message exchange. The
responder has already accepted, but the initiator is still waiting. With many
such exchanges pending, the network can ask for one responder key after
another and test the next one instead. Up to that last query the reduction
sees the same requests either way. How much of the strategy's advantage in
distinguishing real keys from random ones can a single execution transfer to
the reduction's decision input?

Let $\Delta_n(A)$ be the signed real-minus-random gap of strategy $A$, and
$G_n(B)$ the signed gap of a bit test $B$ on the two decision laws. The
\emph{driver} $R$ is the part of a reduction outside its opaque strategy.
Its overhead is polynomial. It runs the strategy once, forward, and cannot
inspect its code or reset it. The same driver must work within the public
query and message bounds even if the strategy's final computation is
inefficient. We compare two rates:
\begin{equation}\label{eq:rates}
 \beta=\sup_{B}\liminf_{n\to\infty}|G_n(B)|,\qquad
 r_*=\sup\{r\ge0:\text{$r$ is achievable}\}.
\end{equation}
Here $B$ is an efficient test without a network oracle. A rate $r$ is achievable
if one uniform driver $R$ satisfies $|G_n(R^A)|\ge r|\Delta_n(A)|$ with zero
additive error on every polynomial budget sequence, for all sufficiently large
parameters and every allowed strategy $A$.
Section~\ref{sec:model} specifies the experiments and common input sizes.

\begin{theorem}[One-execution rate]\label{thm:rate}
Assume independent honest registrations, public communication, no shared private
state and perfect agreement on matching acceptances. Let the key length grow.
Suppose there is an efficiently specified polynomial schedule with joint service
probability tending to one in either of the following regimes:
\begin{itemize}
\item $g\to\infty$ disjoint pairs, one exchange each, with verifiable full openings;
\item $g\to\infty$ disjoint pairs, $m\to\infty$ pending exchanges each, with late
reconstruction from $d=o(m)$ private description bits per pair.
\end{itemize}
For any two decision laws, the optimal rates in~\eqref{eq:rates} satisfy
\begin{equation}\label{eq:equality}
                         r_*=\beta .
\end{equation}
The equality holds also with malicious public-key registration that preserves
the honest subexperiment.
\end{theorem}

\begin{theorem}[Necessary private description rate]\label{thm:storage}
Keep the late-disclosure hypotheses of Theorem~\ref{thm:rate} except for
$d=o(m)$. Assume that every efficient oracle-free test has negligible absolute
gap. If one classical driver satisfies
$|\Delta_n(A)|\le K|G_n(R^A)|+\eta_n$ for a fixed $K>0$ and $\eta_n=o(1)$,
then on every such growing schedule with joint service tending to one,
\begin{equation}\label{eq:storage}
                \liminf_{n\to\infty}\frac{d(n)}{m(n)}\ge\frac1K .
\end{equation}
The length includes all private information needed by the reconstruction map,
including its encoding overhead.
\end{theorem}

The two proofs turn on what an opening would have shown had the network
continued instead of stopping for a test. A certificate settles the comparison
at once. A late description may only put the answers on a list, so the cost
of predicting the next answer matters.

Only the storage bound requires decision hardness. The equality concerns the
proof interface, not the difficulty of the decision problem. Neither theorem
excludes secure two-message protocols or proofs restricted to efficient adversaries.

\section{Experiment and schedules}\label{sec:model}
\subsection{A two-message exposure interface}

At security parameter $n$ the key space $[L]=\{1,\ldots,L\}$ consists of
the $\ell$-bit strings, $L=2^\ell$. Public budgets make the experiments finite.
The directory assigns distinct names. Conditional on any public setup,
different honest users have independent private inputs, including registration
coins and local randomness. Directory updates and honest communication are
public. The experiment needs neither a random oracle nor a common reference
string; the users have no shared private setup.

An initiation sends the first packet and leaves a waiting role. The responder
accepts when sending the second packet; its delivery lets the initiator finish
locally. Acceptances match when the roles and names are reciprocal and the
full transcripts agree. A transcript class is indexed by the ordered names
(initiator, responder) and the full transcript in message order, regardless
of which role reports it. \emph{Perfect agreement} means that a match never has
unequal accepted keys. It does not say how often either party accepts. At a
role's acceptance, an \emph{origin} is a reciprocal sender that has already
sent the exact incoming packet. In particular, a responder can have a waiting
origin and no match yet.

We specify the part of the enhanced Canetti--Krawczyk and perfect-forward-secrecy
interfaces that we use, rather than identifying all variants of eCK or eCK-PFS
\cite{LLM07,CF11,CF12}. The network controls scheduling. The query
$\LongTerm(U)$ returns the owner's private long-term state. The query
$\Ephemeral(s)$ returns the full role tape and private inter-call storage of
role $s$, excluding its separately held accepted key. The query $\Reveal(s)$
returns that key. One bit $b$ governs the entire game: $\Test(s)$ returns the
role's own key at $b=0$, and at $b=1$ a uniform key drawn independently per
transcript class and memoized across matches and repeats.

\paragraph{\texorpdfstring{F\kern.01em reshness}{Freshness} as forbidden conjunctions.}
For a tested role $s$ owned by $U$ with peer $V$, let $E_s$ denote exposure by
$\Ephemeral(s)$ and $T_U$ exposure by $\LongTerm(U)$. Neither $s$ nor any
match may be revealed. The following conjunctions are forbidden over the
\emph{entire} history, in either query order:
\begin{equation}\label{eq:fresh}
          E_s\land T_U,\qquad
          E_o\land T_V \quad\text{for each origin $o$ of $s$ at acceptance.}
\end{equation}
If there is no origin, $V$ must have remained undisclosed through acceptance.
In particular, with an origin, both role tapes may be exposed when neither
long-term state is disclosed. Reveals of other classes and openings of
disjoint pairs are allowed. The arguments require these permissions, not just
the name of a security model.

The score $Q$ is one for a guess of the real game and zero otherwise, with
a common score of $1/2$ on invalid histories (zero would also work). Thus
$\Delta_n(A)=\E_0 Q-\E_1 Q$. Our strategies make at most one Test and no
later query. Their earlier fallbacks are fixed independently of the game bit:
the two genuine laws coincide through the decision to issue Test.

\subsection{The driver and the benchmark}\label{sec:driver}

On a single input from $X_{+,n}$ or $X_{-,n}$, a driver runs one sequential
classical dialogue with $A$, observing its queries and final bit. It can return
arbitrary replies, including impossible histories, abort, ignore the final bit
or process it arbitrarily. It cannot inspect the strategy, learn its private
coins, look ahead, reset it or observe its computation time. Its own clock is
polynomial in the parameter and public budgets, independently of the strategy's
internal work. Uniform efficient procedures implement the genuine experiments.
All scripts fix parsing and default behavior on malformed messages.

Suppressing $n$ when unambiguous, write
\begin{equation}\label{eq:transfer}
 G(B)=\Pr[B(X_+)=1]-\Pr[B(X_-)=1],\qquad
 |\Delta(A)|\le K|G(R^A)|+\eta .
\end{equation}
The inequality is the hypothesis for our finite results, for every
query-bounded strategy, with $K>0$ and $\eta\ge0$. At $\eta=0$ it gives
rate $1/K$. We do not require a common sign. An exact signed identity is
stronger; Appendix~\ref{app:predicates} studies its more limited quantifiers.
The classical benchmark comprises uniform polynomial-time bit tests with no
network oracle. Both sides may use the same permitted decision input sizes.
If a driver chooses a size from public budgets, a test may use that size on
any fixed efficient polynomial schedule. Conversely the driver may use a
test's size independently of the budgets. For a fixed sequence of laws the
size is simply fixed throughout.

\paragraph{Uniform Plain-LWE as a conditional application.}
For $w=20\lceil\log_2(n+1)\rceil$, $q=2^w$ and $H=2^{w/4-1}$, let $M$ be a
uniform matrix over $\mathbb Z_q$ with $n$ columns and any permitted polynomial
row count. The two laws are $(M,Ms+e)$ and $(M,y)$, with $s,y$ independent
uniform vectors of the appropriate dimensions, and independent errors uniform
in $[-H,H-1]\cap\mathbb Z$. All base draws are independent. Here
$\ell=n$. The hardness assumption is negligible absolute gap
for every test in the stated benchmark, for the allowed row counts. It gives
$\beta=0$; the equality itself does not use it. These laws have exact bounded
fair-bit samplers because both $q$ and $2H$ are powers of two.

\subsection{\texorpdfstring{T\kern.01em wo}{Two} different opening conditions}\label{sec:openings}

\paragraph{Schedule convention.}
An efficiently specified polynomial schedule uses one uniform polynomial-time
algorithm on the parameter, public budgets, indices and history. It orders $g$
disjoint honest pairs and supplies the visible opening protocols, indexing,
lengths, public checks, clocks and defaults. In the late case it also extracts
the supplied description and evaluates $F_i$. It chooses $g$ and, when used,
$m$ as powers of two for exact sampling. Budgets cover every stop and the
entire ordinary path, including its last opening.

In initiator--responder order, the record $P_i$ fixes the names and
registrations of pair $i$, the relevant public setup and directory data,
both directions of traffic, acceptance flags and prescribed tape answers.
An opening of pair $i$ consists of efficiently scripted, permitted non-Test
calls. Each prefix of openings must preserve the joint ordinary continuation
and freshness at every later stop. It reveals no later target or match and
creates no forbidden exposure for the target owner or an origin. In each
experiment $h$ lower-bounds the probability of \emph{joint} service.

\begin{definition}[Verifiable full opening]\label{def:full}
Deliver one exchange per pair through completion. For a record $P_i$, an
allowed sequence of non-Test calls and an efficient public check either fail
or certify the unique key of that record. Soundness must hold even on arbitrary
driver-generated replies. Joint service requires successful matches in distinct
classes and successful openings for all pairs, including unrequested openings
in the ordinary continuation.
\end{definition}

For example, generation witnesses and both role tapes may let a verifier
replay registration, the sends and the finish, checking every public value
and acceptance flag. The witnesses must certify supported local histories:
recomputing a key from a purported secret does not suffice. Registration
size is unrestricted by this condition.

\begin{definition}[Late reconstruction]\label{def:late}
For each pair initiate $m$ exchanges, obtain the $m$ accepting responses and
hold all second packets. Collect the full tape answers on both sides. Fix the
records $P_i$ before any Reveal or LongTerm query. For each $i$ there is a
public, polynomial-time total map
\begin{equation}\label{eq:map}
              F_i(P_i,u)\in[L]^m,\qquad u\in\{0,1\}^{d}.
\end{equation}
A later opening supplies a description $u$ reproducing the previously accepted
responder word, even after any prefix of its Reveals. The joint event requires
all acceptances and distinct classes, successful honest continuation delivering
the held packets in order, and correct reconstruction at every required opening,
including hypothetical ones. No test of honest support is required.
\end{definition}

Fixed clocks and defaults make the map total. Its private input length $d$
includes metadata, padding and any necessary length field. For instance,
suppose LongTerm supplies the persistent initiator state and Reveal only
reads a responder key. The exposed tapes already contain the waiting storage,
so the map can deliver the held packets to \emph{one evolving copy} of the
initiator, with no reset between finishes. If a finish needs fresh coins,
independent draws in the initial record also serve in the hypothetical
continuation, preserving the honest delivery law. Every additional secret bit
needed from the opening counts towards $d$; a polynomial public cache does not.
If the opening omits necessary information, small storage alone does not
imply the existence of the map.

\section{Fixed records and verifiable openings}\label{sec:full}

The record can determine a key without determining either user's private
input: compatibility factors across users, whereas matching keys must agree.

\begin{lemma}[Uniqueness on completable records]\label{lem:rectangle}
Under the independence and agreement assumptions, a supported successful
record fixes its vector of matching keys. A supported pending record also
fixes the accepted responder word if at least one compatible initiator
history completes all the matches in the specified local continuation.
\end{lemma}

\begin{proof}
For given public coins and record $P$, a user's compatible inputs are those
that reproduce its outputs on the recorded incoming messages. Each input
includes registration coins and the full local history across sessions.
Compatibility is a Cartesian product: in schedule order, each call receives
the recorded inputs and hence produces the recorded outputs. Local tape
answers restrict only that user's set. Independence gives every combination
positive mass.

For one matched pair write these sets as $S_U(P),S_V(P)$. Perfect agreement
on finite support implies
\[
 K_U(a,P)=K_V(b,P)\qquad
       \text{for all }(a,b)\in S_U(P)\times S_V(P).
\]
With $b$ fixed the left side is constant in $a$, and conversely. The same
argument applies to vectors. For a pending record only the initiator acts
in the continuation. One compatible input that finishes successfully pairs
with \emph{every} compatible responder input, since the responder has already
accepted. All responder words therefore equal that one completed word, even
if other initiator inputs lead to rejection.
\end{proof}

The resulting key or word $k(P)$ is defined by finite enumeration, with a
fixed default elsewhere. Uniqueness does not imply efficient extraction.
For $s$ fixed distinct fresh classes, conditionally on service, let $\pi(P)$ be the
record law before the answers. The two record--answer laws overlap by
\begin{equation}\label{eq:overlap}
 \sum_{P,y}\min\{\pi(P)\ind[y=k(P)],\pi(P)L^{-s}\}=L^{-s}.
\end{equation}
No coupling can put more equal mass on an atom than its smaller mass. Using
the same record and drawing the random answers independently attains the sum.
The calculation says nothing about replies outside honest support. There
the substitute relies on the public check rather than the record law.

\begin{proposition}[Full-opening conflict]\label{prop:full}
Under Definition~\ref{def:full} and~\eqref{eq:transfer} there is an efficient
oracle-free test $B$ satisfying
\begin{equation}\label{eq:full}
              h(1-L^{-1})\le K\bigl(|G(B)|+1/g\bigr)+\eta .
\end{equation}
\end{proposition}

\begin{proof}
The strategy conceals its stopping point by drawing a private uniform
$I\in[g]$ and completing delivery independently of $I$. A missing match or
repeated class ends the run. Otherwise the strategy opens
pairs in order through $I-1$, stopping at the first failed check. On reaching
pair $I$ it tests the responder and returns one exactly when the answer is
$k(P_I)$.

This responder has an origin and a match, and neither owner has
been opened. Each genuine comparison has gap $1-1/L$. Joint success ensures
a comparison, and earlier fallbacks cancel, so $\Delta(A)\ge h(1-L^{-1})$.

On input $x$ the substitute runs the known classical driver locally twice
with the same coins. One script opens pairs until failure or exhaustion;
the other stops for Test. They agree until this choice. If the ordinary
opening at $I$ succeeds, soundness on arbitrary replies certifies the exact
key for the stopped comparison because the record is fixed. At a first
failure there the substitute uses a fair bit instead. After an earlier failure
there is no comparison. Both scripts handle premature termination identically.

At most one index is exceptional. At that index, even arbitrary Boolean
postprocessing changes the output probability by at most $1/2$. Thus the
substitute $B$ satisfies, pointwise in $x$,
\[
 \bigl|\Pr[R^A(x)=1]-\Pr[B(x)=1]\bigr|\le 1/(2g).
\]
Taking the difference under the two input laws costs at most $1/g$.
Substitution in~\eqref{eq:transfer} proves the result. Both local executions
use explicit query lists and the known driver only; the unknown strategy is
neither called nor rewound.
\end{proof}

For $h=1$, $\ell\ge1$, $\eta=0$ and $g\ge4K$, inequality~\eqref{eq:full}
gives $|G(B)|\ge1/(4K)$. Even a sufficiently large \emph{constant} number
of pairs suffices for this conflict under hardness. Increasing a provisioned
table cannot help if the same full openings and service remain available.

\paragraph{Price of an unresolved comparison.}
If the stopping distribution has masses $p_i$ and the first failure is at
$i$, replacing the unknown bit by a coin of bias $z$ gives worst error
$p_i\max\{z,1-z\}$. A driver copying the last bit realizes the two endpoint
errors. Minimizing over $z$ and minimizing the largest $p_i$ gives $1/(2g)$.
The two residuals can have opposite signs. This is sharp for this local
information problem, not a finite optimality claim for all reductions;
Appendix~\ref{app:placement} gives a matching script example.

\section{Prediction with one designated word}\label{sec:prediction}

Late disclosure need not certify a unique key. Instead the record fixes a
list of words, one per private description, possibly with repetitions. The
predictor sees the list and the prefix revealed so far. Its cost on a word
is the sum of its mistake probabilities in predicting successive letters.
The word is fixed independently of the predictor's coins. We minimize the
largest cost on a list, then maximize over lists of the allowed size.

\paragraph{Unrestricted prediction is prior work.}
Br\^anzei and Peres~\cite[Theorem~6]{BP19} give the exact unrestricted
perfect-expert value for randomized prediction over a finite alphabet.
In our notation its piecewise-linear interpolation is
\begin{equation}\label{eq:potential}
 f(x)=\frac{k}{2}+\frac{x-2^k}{2^{k+1}},\qquad
 k=\lfloor\log_2 x\rfloor,\qquad x\ge1 .
\end{equation}
Their game allows an adversary to choose expert advice and outcomes without
seeing the current private prediction. Here each description supplies a fixed
word of advice, and one listed word is correct throughout. We give the
finite-depth argument and exact sampling rule below. Neither $f(N)$ nor the
balanced binary tree giving its lower bound is new here. Our additional
constraint is \emph{zero} mistakes on a designated word.

\begin{lemma}[Unrestricted value, Br\^anzei--Peres]\label{lem:free}
For lists of at most $N$ words, the unrestricted cost is at most $f(N)$.
Equality holds in the worst case for an alphabet of size at least two and
word length $m\ge\lceil\log_2 N\rceil$.
\end{lemma}

\begin{proof}
The potential is increasing and concave, with $f(1)=0$ and $f(2x)=f(x)+1/2$.
Of $M$ surviving descriptions let $M_j>0$ have next symbol $j$. To pay for
each mistake from the drop in potential, it suffices to have
\begin{equation}\label{eq:children}
              p_j\ge [1+f(M_j)-f(M)]_+ ,\qquad [a]_+=\max\{a,0\}.
\end{equation}
For $s>0$ positive terms, concavity bounds their sum by
$s(1+f(M/s)-f(M))$, equal to one for $s=1,2$. For $s=3$,
$f(3x)\ge(f(2x)+f(4x))/2=f(x)+3/4$, so the sum is at most $3/4$.
Two doublings exclude $s\ge4$ by giving a nonpositive bound. Any spare mass
goes to a largest child (fixed tie order), even if all bounds vanish. With
no survivors the prediction is fixed. Along any listed word,
$1-p_j\le f(M)-f(M_j)$ telescopes to at most $f(N)$. When $N=2^d$, the
probabilities are multiples of $2^{-(d+1)}$ and can be sampled with at most
$d+1$ fair bits per prediction.

Conversely, a binary tree recursively splits $N\ge2$ leaves into
$u=\lfloor N/2\rfloor$ and $v=\lceil N/2\rceil$ below distinct symbols,
with fixed padding on short paths. Fair branches force first-step error
at least $1/2$, hence by induction expected cost at least
\[
       \tfrac12+\tfrac12(f(u)+f(v))=\tfrac12+f(N/2)=f(N),
\]
since the adjacent integers belong to a common linear segment. Some word
therefore costs at least $f(N)$. The tree has depth at most
$\lceil\log_2 N\rceil$.
\end{proof}

\begin{theorem}[Designated-path value]\label{thm:pinned}
Among lists of at most $2^d$ words with one designated member, require
perfect prediction on that member. For every length the cost is at most
$a_0=0$ for $d=0$, and for $d\ge1$ at most
\begin{equation}\label{eq:pinned}
                a_d=1+f(2^d-1)=1+\frac d2-2^{-d}.
\end{equation}
These are the exact worst-list values for $m\ge d+1$ and alphabet size at
least two.
\end{theorem}

\begin{proof}
The predictor follows the designated word until the first departure.
That mistake leaves at most $2^d-1$ descriptions. Lemma~\ref{lem:free} with
$k=d-1$ in~\eqref{eq:potential} gives~\eqref{eq:pinned}. With one description
there is no departure or evaluation at zero.

Conversely, let only the designated word start with zero and a worst tree
of $2^d-1$ leaves start with one. Zero cost forces an initial zero almost
surely. On the tree this costs one mistake plus $f(2^d-1)$ in expectation.
The remaining $m-1$ positions suffice.
\end{proof}

With four descriptions, designation raises the worst cost from one to $7/4$,
while dropping the cost on the designated word to zero; honest executions and
arbitrary simulated executions enter opposite sides of~\eqref{eq:transfer}.

\section{Late disclosure and the optimal rate}\label{sec:late}

On the joint service event, agreement fixes the accepted word and
reconstruction places it on the list; in simulation, the efficient test needs
only evidence that the ordinary word is listed.

\begin{proposition}[Finite late-disclosure bound]\label{prop:late}
Under Definition~\ref{def:late}, perfect agreement and~\eqref{eq:transfer},
there is an efficient oracle-free test $B$ such that
\begin{align}
 h-L^{-1}&\le K\bigl(|G(B)|+2E\bigr)+\eta,\label{eq:late}\\
 2E&=\left(1-\frac1g\right)
          \min\left\{1,\frac{d+2-2^{1-d}}{m}\right\}+\frac1g .\label{eq:error}
\end{align}
The term $2E$ pays for removing the strategy; it is not an additive error
allowed to the original reduction.
\end{proposition}

\begin{proof}
\emph{Which word must the strategy predict perfectly?}
For each $P_i$ the strategy lists the $2^d$ words $F_i(P_i,u)$ with
multiplicity. It designates the word from Lemma~\ref{lem:rectangle} if it
exists and is listed, otherwise the first word in description order. This
choice is fixed before the first Reveal. It is correct on joint service and
has a description even on impossible records. Only the strategy needs to
search the support or enumerate the list.

\emph{Stopping experiment.}
The strategy draws independent uniform private indices $I\in[g]$ and $J\in[m]$.
It makes the initial calls of Definition~\ref{def:late}, aborting on a missing
acceptance or repeated class. The indices determine how far it proceeds:
\begin{enumerate}
\item In each group $i<I$ it reveals the responder word in order, then opens
the group. It checks that the supplied description reconstructs \emph{every}
revealed key by~\eqref{eq:map}. Any failure ends the run with the fixed
fallback.
\item In group $I$ it reveals the first $J-1$ positions and tests the responder
at $J$. It indicates real exactly when the reply equals the prediction of
Theorem~\ref{thm:pinned} on this prefix. Prediction coins affect only this
final bit. No query follows.
\end{enumerate}
The stopped path uses $2g$ registrations, $2gm$ role creations, $2gm$ tape
queries, at most $gm-1$ Reveals, at most $g-1$ group openings and one Test.
For the evolving initiator, one LongTerm query suffices per opened group.
The selected responder has a waiting origin. Its group has disclosed neither
long-term state, so both tapes are allowed by~\eqref{eq:fresh}. All earlier
Reveals concern other classes, and opened groups have disjoint owners.

Since the two genuine games agree up to Test, the earlier fallbacks cancel.
In the real game, joint service contributes at least $h$ to the probability
of indicating real: the designated prediction is always right on that event.
In the random game all comparisons together contribute at most $1/L$, since
the answer is uniform independently of the prefix and the prediction. Thus
$\Delta(A)\ge h-1/L$ even if unsuccessful histories reach Test.

\emph{An ordinary continuation.}
The substitute can generate every query without knowing the designation or
prediction. On the same input and coins it runs two local copies of the known
classical driver. The ordinary script always reveals the next key and checks
each whole group on opening, until failure or exhaustion. The other stops at
$(I,J)$. The copies agree up to the choice between Test and Reveal.

In a passing group the ordinary word $W$ is listed. At position $j$ let $Y$
be the Test reply and $\widehat W_j$ the prediction on the common prefix.
The substitute supplies the driver with $\ind[Y=W_j]$ as the final bit, since
\begin{equation}\label{eq:proxy}
 \bigl|\ind[Y=\widehat W_j]-\ind[Y=W_j]\bigr|
                      \le\ind[\widehat W_j\ne W_j].
\end{equation}
The inequality holds pointwise even if the driver changes its answer arbitrarily
on seeing Test. The two reply laws need not agree. Ignoring the bit or
terminating earlier cannot increase the discrepancy. After averaging
over prediction coins, the changes in output probability across the group's
$m$ addresses sum to at most $a_d$.
For $a_d>m/2$ a fair bit at each reached comparison gives the better bound,
hence a cost at most
$A_0=\min\{a_d,m/2\}$.

In the first failing group a fair bit replaces each reached comparison,
at total cost at most $m/2$. Later groups never reach a comparison. Preliminary
failures and all other fallbacks are reproduced exactly. The sum over addresses
is thus at most $(g-1)A_0+m/2$, also when all groups pass since $A_0\le m/2$.
Averaging over the private address and driver coins yields the input-wise bound
\[
 \bigl|\Pr[R^A(x)=1]-\Pr[B(x)=1]\bigr|
 \le E=\frac{(g-1)A_0+m/2}{gm} .
\]
The substitute runs the driver locally at most twice and evaluates the map only
on supplied descriptions. Taking the difference across the two laws and using
\eqref{eq:transfer} and~\eqref{eq:pinned} gives~\eqref{eq:late} and~\eqref{eq:error}.
\end{proof}

Both bounds read $v\le K(|G(B)|+2e)+\eta$, where $v$ is the guaranteed
genuine gap and $e$ bounds the change per input on replacing the strategy.
Each decision law costs at most $e$, namely $1/(2g)$ for full openings and
$E$ for late disclosure. Appendix~\ref{app:quantum} has $e=\sqrt{2p_*-p_*^2}$.

\subsection{What designating the path buys}

\begin{proof}[Proof of Theorem~\ref{thm:storage}]
Since $2E\le(d+2)/m+1/g$, Proposition~\ref{prop:late} gives the finite inequality
\begin{equation}\label{eq:finite-storage}
 \frac dm\ge \frac{h-L^{-1}-\eta}{K}-|G(B)|-\frac2m-\frac1g .
\end{equation}
On each fixed efficient growing schedule the substitute is uniform, so its
gap is negligible by hardness. As $h\to1$, $g,m,\ell\to\infty$ and $\eta\to0$,
the limit inferior gives the claim.
\end{proof}

With mere reconstruction, the genuine word might be listed but not uniquely
determined. Using the unrestricted predictor of Lemma~\ref{lem:free} costs at
most $f(2^d)=d/2$ on any listed word. Averaging the stop now loses $d/(2m)$
on the \emph{genuine} side. The same continuation proof gives
\begin{equation}\label{eq:unrestricted}
 h-L^{-1}-\frac{d}{2m}\le
 K\left(|G(B)|+\left(1-\frac1g\right)\min\{1,d/m\}+\frac1g\right)+\eta .
\end{equation}
Under the same limits and hardness this yields only $2/(1+2K)$. Perfect
agreement makes the designation correct on successful records. Its additional
worst-case cost per passing group is less than one, while the genuine-side
loss disappears entirely. At $K=64/31$ the necessary rate increases from
$62/159$ to $31/64$ bits per pending exchange. The local minimax value is exact;
the storage inequality does not show that this many bits suffice.

If a fixed polynomial bounds private state independently of the schedule,
a larger polynomial $m$ gives $d=o(m)$. A bound polynomial in $n$ and
$\log m$ also permits this choice, with rounding up to powers of two and $g$
growing polynomially. Service, disclosure and reconstruction must hold on
that schedule. A fixed capacity or a tape-query limit may preclude it.

\subsection{Equality of suprema}

\begin{proof}[Proof of Theorem~\ref{thm:rate}]
Any achievable $r>0$ applies on the specified schedule in either regime,
with $K=1/r$ and $\eta=0$ in~\eqref{eq:full} or~\eqref{eq:late}. Joint service
tends to one, $L\to\infty$ and the removal cost vanishes, in the late case
because $d=o(m)$. The single uniform substitute for this schedule has
$\liminf_n |G_n(B)|\ge r$. Taking the supremum gives $r_*\le\beta$.

Conversely, any oracle-free test $B$ can select the game. The driver runs
$B$ once on its input and plays the genuine real game on one, the genuine
random game on zero. It runs the strategy once and returns its scored real
indication, using an independent coin for a fractional score. With
$p_\pm=\Pr[B(X_\pm)=1]$ and $q_b=\E_b Q$, fresh game coins give
\begin{align}
 G(R^A)&=p_+q_0+(1-p_+)q_1-p_-q_0-(1-p_-)q_1\notag\\
       &=(p_+-p_-)(q_0-q_1)=G(B)\Delta(A).\label{eq:selector}
\end{align}
For every $0\le r<\beta$ some test has limit inferior strictly above $r$.
It gives that absolute rate eventually on every budget sequence with zero
additive error, regardless of sign. Rate zero is automatic. The test need
not attain the supremum, and we never interchange limits and suprema.

Malicious users may register arbitrary strings at unused names, even copies
of honest keys, without proof of possession. If independent honest enrollment,
freshness and service are preserved, our honest-only strategies remain legal
and the selector can run the larger genuine game. Both directions survive,
as do the finite bounds and Theorem~\ref{thm:storage}. The upper bounds do
not depend on how malformed peer keys are handled.
\end{proof}

\section{Comparison with security proofs and lower bounds}\label{sec:literature}

Bader, Jager, Li and Sch\"age (BJLS16)~\cite{BJLS16} use meta-reductions to
bound single-to-multi-user losses for several primitives and to limit
non-interactive key exchange (NIKE). Hesse, Hofheinz and Kohl~\cite{HHK18}
extend the NIKE class and obtain a matching $u/2$ loss for their construction
and lower bound, with $u$ parties. Here users provide independent places to
stop, whereas $m$ counts simultaneous waiting roles \emph{within} one pair.
Han, Liu and Gu~\cite{HLG21} show that key encapsulation mechanisms (KEMs)
of polynomially bounded rank incur user-linear loss for enhanced chosen-plaintext
and chosen-ciphertext security under their reductions to non-interactive
assumptions. Our list instead counts descriptions of an entire
accepted word after a record is fixed. Neither short keys nor polynomial rank
alone establishes the opening interface.

Cohn-Gordon, Cremers, Gj\o steen, Jacobsen and Jager~\cite{CCGJJ19} give
implicitly authenticated Diffie--Hellman protocols with loss linear in users
but constant in sessions per user, and a matching restriction for a class of
reductions. For the separate step to full forward secrecy, Gellert et al.~\cite{GGJJ23}
show that confirmation can cost another factor linear in users. Starting
instead from a tightly proved selective notion keeps the overall loss linear.
Our benchmark compares to an oracle-free test, not
to a confirmation compiler or an optimal user-dependent loss.

\begin{table}[!ht]
\centering\footnotesize
\caption{Model-by-model compatibility. Each row identifies a distinction or a
missing implication, not a claim that the cited protocol is insecure.}
\label{tab:crosswalk}
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\linewidth}{@{}P{.225\linewidth}P{.33\linewidth}Y@{}}
\toprule
Work & Security statement or interface & Why there is no contradiction \\
\midrule
LaMacchia--Lauter--Mityagin \cite{LLM07}
 & Enhanced AKE with long-term and ephemeral exposures.
 & An ephemeral-key interface does not imply disclosure of every waiting role's storage. \\
\addlinespace
Cremers--Feltz \cite{CF11,CF12}
 & One-round eCK-PFS in the random oracle model with peer-and-time deniability; eCKw to eCK-PFS compiler for two-message DH-type protocols.
 & Origin-based freshness motivates~\eqref{eq:fresh}; neither result asserts our single-input transfer for all query-bounded strategies. \\
\addlinespace
Yang--Chen--Luo \cite{YCL18}
 & Two-message eCK-PFS using a one-time CCA-secure KEM and other components; ideal-lattice instantiation.
 & Component bounds do not give uniform zero-error transfer to a single decision law under both tape exposures. \\
\addlinespace
Jager--Kiltz--Riepel--Sch\"age \cite{JKRS21}
 & Single-bit-guess tight AKE, including forward secrecy and state corruption, in the random oracle model.
 & The random oracle and non-committing KEM simulation are not the public, independently replayable experiment of Section~\ref{sec:model}. \\
\addlinespace
Han et al.~\cite{Han21} (CRYPTO 2021)
 & Standard-model tight AKE from signatures and KEMs.
 & Their two-message theorem excludes state reveals and replays; it does not grant our late openings. \\
\addlinespace
Han--Liu--Gu~\cite{HLG21} (ASIACRYPT 2021)
 & Matching lower and upper bounds for enhanced multi-user KEM security.
 & Rank constrains a KEM under corruptions, not the private description needed to reconstruct an entire pending word. \\
\addlinespace
Han--Liu--Wang--Gu \cite{HLWG23}
 & Almost-tight LWE signatures and encryption under adaptive corruptions.
 & The primitives are not AKE; loss independent of user count can still grow with the security parameter. \\
\addlinespace
Pan--Wagner--Zeng \cite{PWZ23}
 & Tight lattice AKE via one-way security against checkable chosen-ciphertext attacks.
 & The weak-forward-secrecy starting point used in~\cite{PRZ24} does not give our eCK-PFS exposure experiment. \\
\addlinespace
Pan--Riepel--Zeng \cite{PRZ24}
 & One-way verifiable weak forward secrecy upgraded via confirmation in the random oracle model.
 & The confirmed protocol has three messages. The quantum random-oracle reduction is not tight overall. \\
\addlinespace
DAKE \cite{DAKE25}
 & Two messages for eCKw; three for eCK-PFS with mutual explicit authentication.
 & The two-message variant gives only responder-side explicit authentication. Neither result implies universal transfer. \\
\addlinespace
Zhao et al.\ \cite{Zhao26}
 & Forward-secure authenticated KEMs for post-identity eCK-PFS in classical and quantum random oracle models.
 & The oracle interfaces and exposure guarantees do not identify the one-input, no-oracle experiment here. \\
\addlinespace
Zhou et al.\ \cite{TLS26}
 & Modular bounds for post-quantum TLS~1.3 (standard model) and KEMTLS (random oracle model).
 & Neither a multi-stage handshake nor a sum of component advantages is the two-message transfer in~\eqref{eq:transfer}. \\
\addlinespace
Barooti et al.\ \cite{Barooti23}
 & Immediate decryption and active attack detection in messaging.
 & Their linear communication bound counts message history, not private descriptions of pending AKE keys. \\
\bottomrule
\end{tabularx}
\end{table}

\section{Scope and interpretation}\label{sec:scope}

Full forward secrecy by itself says nothing about simultaneous exposure of
both role tapes. Even a loss independent of users and sessions may come with
additive error or depend on the caller's running time. As Table~\ref{tab:crosswalk}
illustrates, the question is whether a common forward reduction guarantees
transfer in the very experiment that admits these exposures, perfect matching
agreement and joint service under one of the two opening conditions.

The timing of disclosure matters even if the amount of disclosed state is
known. A full opening must convince a public verifier of the key at a fixed
record. A late opening need not convince anyone that the record is honest.
It must instead explain the keys already accepted, however far the network
has proceeded through the permitted sequence of Reveals.

\paragraph{Where the argument stops.}
An efficient adversary may be unable to compute $k(P)$ or enumerate the
descriptions. Covering every opaque query-bounded strategy is a stronger
requirement. Code-dependent proofs, rewinding and advance knowledge of
private choices lie outside it, as do other freshness rules.
Appendix~\ref{app:predicates} identifies cases where efficient final predicates
suffice. Appendix~\ref{app:indices} treats private indices and public sampling.

\paragraph{Quantum computation.}
With a quantum driver and classical dialogue the rate equality holds against
a quantum benchmark. The square-root disturbance bound in Appendix~\ref{app:quantum}
does not yield the classical $1/K$ coefficient at linear storage. Coherent
access to the strategy or its inverse, or a superposition of private stops,
would change the interface.

\subsection{Provisioned capacity and nonzero disagreement}\label{sec:provision}

Suppose registration fixes a public capacity $C(n)$. Each owner samples a
private table and coins independently, with no shared private setup. Sessions
consume fresh independent entries; service is promised only within capacity.
For a full opening, the permitted witnesses must certify registration, the
relevant entries, both sends and the local finish against the public record,
even on simulated replies. For a late opening the table matters only insofar
as reconstruction by~\eqref{eq:map} needs it after a required Reveal prefix.
The necessary private encoding counts towards $d$. Choosing $m>C(n)$ to
reduce $d/m$ would exceed the service promise. The cap need not prevent
full openings or a growing schedule within capacity that already has $d=o(m)$.

Near-perfect agreement poses a different problem. In an abstract scan the
responder combines $D$ independent $n$-bit shares by exclusive-or. Each
coordinate has $t$ successive groups of four positions. Given public tags,
shares and checks, both position lists are independent and uniform across
groups and coordinates. Coincidence yields the true $2D$-bit check and share;
otherwise the inspected string is independently uniform, with an $n$-bit
suffix independent of its prefix. The initiator takes the first check match
per coordinate, rejecting any failed scan. Sessions match exactly if all
scans succeed. These are model assumptions, not implementation claims.

One group is skipped with probability $r_0=\tfrac34(1-2^{-2D})$. Conditional
on at least one hit in $t$ groups, the first hit is genuine with probability
\[
 p=\frac{\sum_{j=0}^{t-1}r_0^j/4}{1-r_0^t}
   =\frac{1}{1+3\cdot2^{-2D}} .
\]
Since the conditional probabilities do not depend on the conditioning values,
the independent scans give
\begin{align*}
 \Pr[\text{match}]&=(1-r_0^t)^D,\\
 \Pr[\text{disagree}\mid\text{match}]&=(1-p^D)(1-2^{-n}),\\
 \Pr[\text{match and disagree}]&=(1-r_0^t)^D(1-p^D)(1-2^{-n}).
\end{align*}
Indeed a single dummy suffix makes the exclusive-or error uniform, whereas
all genuine hits give zero error. The joint probability is strictly positive
for positive finite $D,t,n$, including $D=nw$ and $t=8D$. Rejection and
disagreement are different events. Enlarging the fields can make the latter
rare but cannot justify the uniqueness step in Lemma~\ref{lem:rectangle}.

\appendix
\section{Efficient final predicates}\label{app:predicates}

Can efficient final predicates suffice when the strategy itself uses a
support search? For fixed parameter and budgets, all queries come from an
efficient script. Only its final comparison need be expensive, and no query
depends on that comparison. The polynomially padded view $v$ includes the
private stop, necessary initial coins, replies and terminal status. With fallbacks fixed,
let $\phi(v)$ be the probability of returning one and $R^\phi$ the driver
with this script. All allowed predicates share one driver and coefficient,
with sufficient clock padding and no code or timing information. Hardwired
tests are quantified at this parameter. Infinitely many pointwise failures
would also give one hardwired family contradicting an eventual guarantee
against all nonuniform polynomial-size families.

\paragraph{Signed identity.}
For either $T(\phi)=\Delta(\phi)$ or $T(\phi)=G(R^\phi)$, conditioning on
the view and the driver's response to the two possible last bits gives
\begin{equation}\label{eq:affine}
 T(\phi)=T(0)+\sum_v \phi(v)\bigl(T(e_v)-T(0)\bigr),
 \qquad e_v(w)=\ind[w=v].
\end{equation}
Invalidity scores and exits contribute affine terms as well. If $\Delta=KG$
holds exactly for zero and every point predicate, it holds for every final
comparison, by~\eqref{eq:affine}. Point tests only compare polynomial-length
strings. No efficient machine evaluates the sum. This recovers the finite
bounds for this signed guarantee, without any sampling assumption on the
decision laws. Approximate pointwise identities need not survive an
exponentially long sum.

\paragraph{Precision assumption for the two absolute-value extensions.}
Both extensions assume exact sampling of \emph{each decision law} $X_+$ and
$X_-$ with polynomially many independent fair bits. The same convention applies
to the genuine experiments, classical driver, visible script and efficient base
predicates. Padding their tapes gives what the argument needs: a common
polynomial-bit dyadic denominator for the induced coefficients. A driver clock
alone cannot guarantee this for external laws. The uniform Plain-LWE laws of
Section~\ref{sec:driver} satisfy the sampling condition. Neither main theorem
needs these precision assumptions.

\paragraph{Balanced driver.}
We center the comparison by writing $\phi=(1+z)/2$ for $z(v)\in[-1,1]$.
A fair last bit has zero genuine gap because pre-Test histories and validity
decisions have identical laws. Suppose also
$G(R^{1/2})=0$. By~\eqref{eq:affine}, the two gaps are linear forms
$D\cdot z$ and $A\cdot z$. Assume the exact absolute inequality for all
hardwired one- and two-point perturbations of the fair bit at the dyadic
precision just specified. For distinct $v,w$ the relevant perturbation is
\[
                    z=(A_w e_v-A_v e_w)/2 .
\]
The centered coefficients have magnitude at most one, and the decision-law
and clock hypotheses make the perturbation exactly samplable with polynomial
advice. Uniform computation of $A_v$ is not required. The driver form is zero,
so $D_vA_w-D_wA_v=0$. If $A=0$, single points force $D=0$; otherwise $D$
is proportional to $A$ with absolute factor at most $K$, again by single points.
The inequality thus extends to every final predicate.

\paragraph{Nonzero offset.}
Under the same bounded samplers and fair-coin clocks, suppose
$b=G(R^{1/2})\ne0$. For an efficient $\phi=(1+z)/2$ let
$D=\Delta(\phi)$, $C=G(R^\phi)-b$. We assume the absolute zero-error guarantee
for mixtures of $\phi$ or its complement with a fair bit, with sufficiently
precise hardwired dyadic weights. For those $t\in[-1,1]$ it says
\begin{equation}\label{eq:offset}
                    |tD|\le K|b+tC| .
\end{equation}
There is a common denominator $2^Q$ for $b,C,D$ with polynomial $Q$.
If $D\ne0$ and $|C|\ge|b|$, the root $t_*=-b/C$ lies in the interval and
satisfies $|t_*|\ge2^{-Q-1}$, since $|C|\le2$. Also $|D|\ge2^{-Q}$. A dyadic
$t$ inside the interval within $2^{-2Q-5}/(1+K)$ of $t_*$ has
$|tD|\ge2^{-2Q-2}$ but $K|b+tC|\le2^{-2Q-4}$, a contradiction. This takes
polynomial precision for fixed $K$. Hence $|C|<|b|$ when $D\ne0$. Choosing
the better endpoint $t=\pm1$ gives $|D|\le K|b|$, also true for $D=0$.
The efficient fair-bit simulation of this script therefore suffices for every
such efficient predicate. This conclusion alone need not yield a constant gap:
all the efficient predicates could have small advantage.

\section{Private indices and a fixed menu}\label{app:indices}

A deterministic strategy can ignore an external random tape and keep a fixed
index $s$ private. Here $s$ comprises the stopping address, prediction coins
and any independent continuation draws. With deterministic fallbacks the
average over $s$ gives genuine signed gap at least $v$, where
$v=h(1-L^{-1})$ for full openings and $v=h-L^{-1}$ for late disclosure.
Let $e=1/(2g)$ or $E$ respectively. For a fixed driver the substitutes $B_s$
with fixed indices obey
\[
          \E_s\bigl|G(R^{A_s})-G(B_s)\bigr|\le 2e .
\]
This follows by taking absolute differences at each input before averaging
under the two laws. Averaging prediction coins gives the mistake probabilities
used in~\eqref{eq:proxy}. For a signed identity one may simply average the
machines. Point-test identities can also be applied separately at each index.

Now suppose~\eqref{eq:transfer} uses the maximum absolute gap over a fixed menu
of $t$ drivers with a common input format. Summing their errors changes the
expected maximum by at most $2te$. If both input laws have public efficient
samplers, then for any inverse-polynomial $\tau>0$ there is one efficient
oracle-free test $B$ with
\begin{equation}\label{eq:menu}
                     v\le K\bigl(|G(B)|+2te+\tau\bigr)+\eta .
\end{equation}
The test samples $s$ and estimates each substitute's signed gap on
$J=\lceil4t/\tau^2\rceil$ independent input pairs. It selects the largest
absolute estimate and runs that substitute on the supplied input with fresh
coins, orienting the result by the estimated sign.

Each estimate has variance at most $1/J$, since its samples
lie in $[-1,1]$. The expected maximum absolute error is at most $\sqrt{t/J}$
by bounding the maximum squared error by their sum. Selection and orientation
lose at most twice that maximum, proving~\eqref{eq:menu}. No estimation or
public sampling is needed for the primary single-driver, private-randomness
result.

\section{A finite placement example}\label{app:placement}

The ordered full-opening script admits an exact example. Suppose the joint law of a
successful record $P$, its opening and its unique key $k(P)$ is publicly
samplable. Pairs are independent and identically distributed, with external
address labels and certain service. The input $(P,Y)$ contains no opening.
In the plus law $Y=k(P)$. In the minus law $Y=k(P)\oplus Z$, where each
nonzero offset has mass $c/L$ and zero has mass $1-c(1-1/L)$, for
$1\le c\le L/(L-1)$. Conditional on $P$ the signed answer law is
$c(\delta_{k(P)}-U_L)$, with $U_L$ uniform.

The driver places the record at a private uniform address and samples all
others with their openings. A request to open this record triggers a fixed
fallback independent of $Y$. An earlier Test elsewhere also ignores $Y$.
Both cases have zero gap because the record marginals agree. On a hit the
Test answer is $Y$. Every honest stopping path has placement weight $1/g$,
so every final predicate of the script satisfies
\[
                   G(R^A)=(c/g)\Delta(A).
\]
The equality comparison has gap $1-1/L$ in the genuine game, attaining $1/g$
in the placement experiment at the endpoint. Bounded fair coins allow dyadic
$c$ approaching that endpoint, or the endpoint itself at $\ell=1$. This is a
finite script benchmark, not a hardness assumption or a construction for
the decision family of Section~\ref{sec:driver}.

\section{Quantum internal computation with classical calls}\label{app:quantum}

The classical substitute reuses a random tape. A quantum substitute cannot
simply copy the residual state. We assume known uniform polynomial quantum
circuits for the driver, with efficient controlled gates and adjoints, and
compare it to efficient quantum tests. The decision input and the single
dialogue with the opaque strategy remain classical.

\begin{proposition}[Quantum removal]\label{prop:quantum}
For full openings put $v=h(1-L^{-1})$, $p_*=1/g$. For late disclosure put
$v=h-L^{-1}$ and
\[
                   p_*=\frac{(g-1)\min\{m,a_d\}+m}{gm} .
\]
Under the respective hypotheses there is an efficient oracle-free quantum
test $B$ such that
\begin{equation}\label{eq:quantum}
             v\le K\bigl(|G(B)|+2\sqrt{2p_*-p_*^2}\bigr)+\eta .
\end{equation}
In both regimes of Theorem~\ref{thm:rate} the optimal quantum transfer rate
equals the quantum oracle-free benchmark.
\end{proposition}

\begin{proof}
The substitute reproduces the measured prefix up to Test, including early
exits. The ordinary alternative opens and checks the pair for full openings
or requests just the next Reveal for late disclosure. Errors have a distinct
failure label. History and private coins fix the target $z$: the designated
key or sampled prediction, respectively. The substitute never computes $z$.

On the known driver, the ordinary alternative is implemented by a unitary
$U$ with clean workspace and a common padded clock. Registers holding fresh
randomness and measurement outcomes control later gates, and reversible
checks retain their intermediate bits.

After applying $U$, the substitute copies the label in the computational
basis to a separate register and undoes $U$ on the original registers.
Only known circuits are inverted. The stopped computation compares against
the copied label.

For a purification $|\psi\rangle$ of the conditional pre-Test state including
the clean workspace, let $\Pi_z$ project the ordinary output onto label $z$ and
let $p$ be its ordinary probability of missing $z$. The overlap with the
ideal untouched state carrying the correct separate label is exactly
\[
                \langle\psi|U^\dagger\Pi_z U|\psi\rangle=1-p .
\]
For two unit vectors of overlap $c$, the difference of their projectors has
trace zero, rank at most two and squared Hilbert--Schmidt norm $2(1-|c|^2)$.
Its nonzero eigenvalues, if any, are $\pm\sqrt{1-|c|^2}$. A subsequent bit
event is an operator between zero and the identity. Its probability therefore
changes by at most $\sqrt{2p-p^2}$, including all further postprocessing.

For each stop the measured prefix law equals the corresponding prefix law
of the ordinary continuation. This statement relates classical distributions;
it needs no joint copy of incompatible quantum branches. Paths that have
already terminated cost zero. Averaging over stops thus counts ordinary misses
divided by the number of addresses. For full openings only the first failed
opening can contribute. For late disclosure every passing group costs at most
$\min\{m,a_d\}$ in expectation over the independent prediction coins, and at
most one failing group costs $m$. Hence $\E p\le p_*$. By Cauchy--Schwarz,
\[
 \E\sqrt{2p-p^2}\le\sqrt{2\E p-\E p^2}
       \le\sqrt{2\E p-(\E p)^2}\le\sqrt{2p_*-p_*^2} .
\]
Subtracting the two input laws gives~\eqref{eq:quantum}. In the indicated
regimes $p_*\to0$, so the upper bound follows as before. Measuring the
quantum selector's bit before running the genuine game gives the same
converse~\eqref{eq:selector}.
\end{proof}

Any larger session interface retaining the classical subexperiment still
admits these strategies. Coherent access to the unknown strategy is outside
the model. When $d$ grows linearly with $m$, the disturbance bound need not
vanish and does not identify a sharp quantum storage coefficient.

\section*{Reproducibility}
The accompanying \texttt{verify.py} is an offline Python program using exact
rational arithmetic. Its twelve finite checks cover the scan probabilities,
transcript rectangles, support overlap, prediction recurrences and word lists,
stop-order and first-failure cost accounting, delayed schedules, arbitrary stopped replies, the selector
and placement identities, affine predicates, nonzero offsets and the quantum
overlap calculation. For example, it enumerates branching partitions through
twenty descriptions without assuming binary branching. The command is
\begin{center}
\texttt{OMP\_NUM\_THREADS=1 python3 -I -B -W error verify.py}
\end{center}
These finite checks establish neither asymptotic claims nor hardness.
Whether a protocol supplies the openings after each permitted prefix depends
on its disclosure rules, which the program does not check.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}